\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Deligne's Wild Lefschetz Problem and a Sharp Degree Bound},pdfauthor={Sayed Barez}}
\newtheorem{theorem}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{remark}

\newcommand{\cO}{\mathcal O}

\newcommand{\PP}{\mathbf P}
\newcommand{\AAff}{\mathbf A}
\newcommand{\FF}{\mathbf F}
\newcommand{\Ql}{\overline{\mathbf Q}_{\ell}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\reg}{\mathrm{reg}}
\newcommand{\sing}{\mathrm{sing}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\ord}{\operatorname{ord}}

\allowdisplaybreaks[1]
\title{\LARGE Deligne's Wild Lefschetz Problem\\[3pt]and a Sharp Degree Bound}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Let $X$ be a normal projective variety of dimension $m\ge 2$ over an algebraically closed field of positive characteristic, with hyperplane class $H$. Fix an effective Cartier divisor $R$ supported on the boundary of an open set $U$ obtained by removing a divisor. If $dH^m>R\cdot H^{m-1}$, a single general hypersurface of degree $d$ preserves the monodromy image of every lisse sheaf on $U$ whose logarithmic breaks on curves are bounded by $R$. The section is independent of the rank and the coefficient prime. The strict inequality is optimal on the projective plane. We obtain a single smooth curve by iteration and give a version over finite fields with prescribed points and tangent lines. The proof converts the splitting of Abbes--Saito tubes into bounds on all Taylor coefficients. These bounds separate the branches of the restricted cover after a controlled number of point blowups.
\end{abstract}

\section{One section for all ranks}\label{sec:intro}

Given a smooth connected variety in positive characteristic, can one find a single smooth curve on which
every local system of bounded ramification and rank has the same monodromy as on the variety? Deligne's
question is recorded by Esnault and Srinivas \cite[Introduction]{ES}. Hu and Teyssier \cite[Question
1.3]{HT} ask for one hypersurface section in a fixed projective embedding. We answer both questions with
a degree bound independent of the rank.

Let $k$ be algebraically closed of characteristic $p>0$. Let $X\subset\PP_k^N$ be an integral normal
projective variety of dimension $m\ge 2$, with hyperplane class $H$. Fix effective Cartier divisors $D$
and $R$ on $X$, with $|R|\subseteq |D|$, and put
\[
             U=X\setminus |D|,\qquad \Delta=D_{\red}.
\]
Both divisors may be zero. We regard $\Delta$ as a reduced Weil divisor, so that $\Delta\cdot H^{m-1}$
denotes its degree as a cycle.

A finite étale cover $V\to U$ is \emph{bounded by $R$} if it satisfies the following condition. For
every smooth connected curve $T$ and morphism $h\colon T\to X$ with generic point in $U$, and every
$x\in h^{-1}(|D|)$, the upper numbering subgroups of the local absolute Galois group at $x$ of
indices
\[
                         r>\ord_x(h^*R)
\]
act trivially on the geometric sheets of the pullback over the punctured trait. The analogous condition
for a continuous representation of $\pi_1^{\et}(U)$ uses its action on the representation space. This is
a weak upper bound on the largest logarithmic break. A bound on the Swan conductor implies it, since the
Swan conductor sums the nonnegative breaks with multiplicities. Properness of $X$ allows us to test on
smooth projective curves by completing $T$ and extending $h$.

\begin{theorem}[Wild Lefschetz]\label{th:main}
Suppose that $d$ is a positive integer and
\begin{equation}\label{eq:degree}
                        d H^m>R\cdot H^{m-1}.
\end{equation}
There is a dense open set of degree $d$ hypersurfaces $P\subset\PP_k^N$ such that $M=X\cap P$ is
integral, meets $U$, and
\[
                        V\times_U(M\cap U)
                    \quad\text{is connected}
\]
for every connected finite étale cover $V\to U$ bounded by $R$. The same $M$ preserves the full
monodromy image of every lisse $\Ql$-sheaf with this bound, simultaneously for all ranks and all primes
$\ell\ne p$.
\end{theorem}

For a specified section $M$ we use the following geometric conditions. Require $M$ to be integral, to
meet $U$, to be smooth on $X_{\reg}$, and to satisfy $\dim(M\cap X_{\sing})\le m-3$. A dimension bound
of $-1$ means the set is empty. Put
\[
          \Sigma=X_{\sing}\cup\operatorname{Sing}(\Delta).
\]
We call such a section \emph{transverse} if it meets the smooth part of $\Delta$ in $X_{\reg}$
transversely and $\dim(M\cap\Sigma)\le m-3$. General sections are transverse by Bertini. The proof of
Theorem~\ref{th:main} works for every transverse section. If we drop transversality while retaining the
other geometric conditions, it suffices to replace \eqref{eq:degree}
by
\begin{equation}\label{eq:rough}
                  dH^m>(R+\Delta)\cdot H^{m-1}.
\end{equation}

\begin{theorem}[A single curve]\label{th:curve}
With $d$ as in \eqref{eq:degree}, one can choose $m-1$ successive hypersurfaces of degree $d$ whose
intersection with $X$ is a smooth integral curve $C\subset X_{\reg}$ meeting $U$. The
map
\[
                   \pi_1^{\et}(C\cap U)\longrightarrow
                   \pi_1^{\et}(U,R)
\]
is surjective, where the target is the common quotient defined by all finite covers bounded by $R$. In
particular $C\cap U$ preserves all the monodromy images in Theorem~\ref{th:main}.
\end{theorem}

Here and throughout, geometric base points are chosen on the section and mapped to the ambient space.
Changing these choices conjugates the images. We give the finite field version, with prescribed closed
points and tangent lines, in Theorem~\ref{th:finite}.

\subsection*{Relation to earlier results}

For rank one, Kerz and Saito \cite{KS} treat abelian fundamental groups with modulus, and Esnault and
Srinivas \cite[Theorem 1.2]{ES} give the single-curve theorem for a normal compactification. For higher
rank, Hu and Teyssier \cite[Theorems 1.4--1.5]{HT} construct a finite family of hyperplanes for finite
coefficients and bounded rank, with a member preserving the monodromy of each given local system.
Theorem~\ref{th:main} fixes one section before the cover or local system is chosen.
Corollary~\ref{cor:open} gives the formulation with Swan conductors on a normal proper compactification.
We make no semisimplicity assumption on the étale local systems.

\subsection*{Proof strategy}

On a surface the relevant inequality for a transverse curve is $C^2>R\cdot C$. We blow up the points at
infinity on $C$ a total of $R\cdot C$ times. The strict transform retains positive square. A local
Taylor estimate proves that its full inverse image in the normalized cover is regular. If this inverse
image had two components, their classes would be orthogonal and both would have positive square. The
Hodge index theorem rules this out.

Sections~\ref{sec:tube} and~\ref{sec:local} prove the local assertion, including a variant for
non-transverse intersections. Section~\ref{sec:surface} proves connectedness and explains a second
estimate using the relative canonical divisor. Section~\ref{sec:cut} passes to higher dimensions. The
auxiliary surfaces in that step may depend on the individual cover. Section~\ref{sec:finite} treats
arithmetic monodromy. Section~\ref{sec:sharp} shows why equality in \eqref{eq:degree}
fails.

\section{From a split tube to Taylor coefficients}\label{sec:tube}

Let $K$ be a complete discretely valued field, with $v$ normalized by $v(\pi)=1$ for a uniformizer
$\pi$. Use the same valuation on algebraic extensions and write $|x|=q^{v(x)}$, $0<q<1$. Denote by
$G_K^a$ and $G_{K,\log}^a$ the nonlogarithmic and logarithmic Abbes--Saito filtrations. For a finite
separable field extension $L/K$ we use the action of $G_K$ on the set of $K$-embeddings of $L$ into a
fixed algebraic closure.

Consider a ring homomorphism
\[
                 \tau\colon\cO_K\longrightarrow\cO_K[[T]],
                 \qquad \tau(b)\equiv b\pmod T .
\]
Every nonzero element of $\cO_K$ goes to a unit of $K[[T]]$. Thus $\tau$ induces a homomorphism on $K$.
By formal étaleness, applied successively modulo $T^j$, it extends uniquely to a homomorphism $L\to
L[[T]]$ reducing to the identity. Write
\[
                        \tau(b)=\sum_{i\ge 0}\partial_i(b)T^i .
\]
The operators $\partial_i$ are Taylor coefficients, with no factorial denominators.

\begin{lem}[Taylor estimate]\label{lem:tay}
Suppose $c\ge1$ and $G_K^a$ acts trivially on the embeddings of $L$ for each rational $a>c$. Then
\begin{equation}\label{eq:tay}
              v(\partial_i(b))\ge -ic
              \qquad (b\in\cO_L,\ i\ge0).
\end{equation}
The homomorphism $\tau$ need not fix a uniformizer.
\end{lem}

\begin{proof}
Choose a finite tuple $\xi=(\xi_1,\ldots,\xi_s)$ of integral generators of $\cO_L$ over $\cO_K$. Let
$\mathfrak a$ be the kernel of evaluation at $\xi$ in $\cO_K[X_1,\ldots,X_s]$. In a neighborhood of the
closed point of $\Spec\cO_L$ the ideal is generated by $s$ polynomials $F_1,\ldots,F_s$ of $\mathfrak
a$. Indeed a regular local ring mapping onto a regular local ring has kernel generated by a regular
sequence of length the difference of the dimensions, here $s$. We can clear denominators that are units
at the closed point. Write $F=(F_1,\ldots,F_s)$.

Fix rational numbers $h>a>c$. Over a completed algebraic closure, consider the tube in the unit polydisc
defined by
\[
              |f(x)|\le q^a\quad(f\in\mathfrak a).
\]
By Abbes and Saito \cite[Section 3.1, Remark 3.5 and Proposition 6.1]{AS}, the geometric connected
components are indexed by the $G_K^a$-orbits of the embeddings, and $F$ maps the tube finitely and
flatly onto the closed polydisc of polyradius $q^a$, of degree $[L:K]$. In the finite flat assertion we
take the base algebra to be $\cO_K$ and the relative complete intersection to be $\cO_L$. The tube
specializes into the open set on which the chosen equations generate the
ideal.

There are exactly $[L:K]$ components. Since the target polydisc is connected, each component has
constant positive rank over it, so each has rank one. A finite locally free algebra of rank one is the
base algebra via the unit. Thus on the component through a fixed embedding of $\xi$ there is an inverse
section $x(z)$ such that
\[
                   F(x(z))=z,\qquad x(0)=\xi,\qquad
                   \|x\|_{\mathrm{Gauss}}\le1 .
\]
The last bound follows from containment in the unit polydisc and the maximum modulus formula for a polydisc.

Apply $\tau$ to the coefficients of $F$ to obtain $F^\tau$. On the product of the $z$-polydisc and the
$T$-disc of radius $q^h$, the tuple
\[
                         G(z,T)=(F-F^\tau)(x(z))
\]
has Gauss norm at most $q^h$. Indeed, the term constant in $T$ vanishes and all remaining coefficients
are integral before evaluation at $x(z)$. Put the maximum of the Gauss norms on tuples in the Tate
algebra of the $T$-disc. On the closed ball of radius $q^a$ the substitution $z(T)\mapsto G(z(T),T)$ has
Lipschitz constant at most $q^{h-a}$. To see this, scale the $z$-variables to unit radius and telescope
a difference of two evaluations of each monomial. The ultrametric inequality bounds the difference by
the maximum of the resulting terms, and scaling back costs $q^{-a}$.

The ball is complete, the substitution maps it into itself, and $q^{h-a}<1$. The fixed point $z(T)$
therefore exists and has $z(0)=0$. It gives
\[
                           F^\tau(x(z(T)))=0.
\]
As a formal solution this tuple satisfies the entire transformed ideal. Indeed the localization
denominators used to express its elements in terms of the $F_j$ still have nonzero constant term when
evaluated at the solution. The tuple thus defines the formally étale lift of the chosen embedding.
Uniqueness identifies its coefficients with the images of the $\partial_i(\xi_j)$.

The tuple has norm at most one on the $T$-disc. Every $b\in\cO_L$ is a polynomial in $\xi$ with
coefficients in $\cO_K$, whose transforms also have norm at most one. Hence $|\partial_i(b)|q^{hi}\le1$.
Letting $a,h$ decrease to $c$ proves \eqref{eq:tay}.
\end{proof}

\section{A local product after point blowups}\label{sec:local}

Let $P$ be a smooth surface, $B$ a reduced divisor on it and $A$ an effective divisor supported on $B$.
Let $C\subset P$ be a smooth curve having no component in $B$. Fix a closed point $x\in C\cap B$. In a
neighborhood of $x$ consider a finite étale cover of the complement of $B$ bounded by $A$. The cover may
be disconnected here. Write
\[
           \mathcal R=\cO_{P,x},\qquad
           \mathcal S=\text{the finite normalization of $\mathcal R$ in the cover}.
\]
Choose étale coordinates $(t,u)$ centered at $x$ with $C=(u=0)$. If $B$ is smooth at $x$ and transverse
to $C$, choose $t$ to define $B$. In the other cases $t$ need only be a parameter on
$C$.

The Taylor substitution $t\mapsto t,\ u\mapsto u+T$ lifts to $\mathcal R\to\mathcal R[[T]]$ by the étale
coordinate chart. If $g$ defines $B$, formal étaleness extends the map uniquely to $\mathcal
S[1/g]\to\mathcal S[1/g][[T]]$ with identity constant term. We continue to denote its coefficients by
$\partial_i$.

\subsection{Clearing the poles}

For each prime component $Z$ of $B$ through $x$, put $a_Z=\ord_Z A$. Let $K_Z$ be the completed field at
its generic point. We first record the bound
\begin{equation}\label{eq:comparison}
 G_{K_Z}^{\,r}\ \text{acts trivially on the sheets for every }r>a_Z+1 .
\end{equation}
To prove it, restrict to an open neighborhood of the generic point on which $Z$ is smooth and the only
boundary component. Use the permutation local system with coefficients in a finite field of
characteristic $\ell\ne p$. Permutation matrices act faithfully on the set of basis vectors, even if
$\ell$ divides the order of the permutation group. Hu's curve formula \cite{Hu}, in the form of
\cite[Theorem 3.7]{HTB}, identifies its generic logarithmic conductor with the supremum of the
logarithmic conductors on smooth test curves divided by their intersection multiplicity with $Z$. Our
bound gives a supremum at most $a_Z$. Now use
\[
                        G_{K_Z}^{s+1}\subseteq G_{K_Z,\log}^s
                   \qquad(s\ge0)
\]
from \cite[Proposition 3.15]{AS} or \cite[Proposition 2.3]{HTB}. In particular, \eqref{eq:comparison}
applies to the embeddings of every field factor of the cover over $K_Z$.

\begin{lem}\label{lem:clear}
At a transverse point of the smooth boundary choose $a$ to be a local equation of $A$. At any other
point choose $a$ to be a local equation of $A+B$. Then
\begin{equation}\label{eq:clear}
                  a^i\partial_i(b)\in\mathcal S
                  \qquad(b\in\mathcal S,\ i\ge0).
\end{equation}
\end{lem}

\begin{proof}
First use a local equation of $A+B$ without any transversality hypothesis. Each $\partial_i(b)$ is
already regular away from $B$. It suffices by normality to test the height-one primes above its
components. At a component $Z$ the base Taylor map extends integrally to $\mathcal R_{(Z)}$ since
elements outside the prime have unit constant term there. It extends coefficientwise to the completed
valuation ring as well. In fact, if $\pi$ is a uniformizer, then for $j\ge i$ the product rule
gives
\[
            \partial_i(\pi^j\mathcal R_{(Z)})
                      \subseteq \pi^{j-i}\mathcal R_{(Z)}.
\]
At least $j-i$ copies of $\pi$ occur in degree zero in each summand. This also shows why allowing the
uniformizer to move in Lemma~\ref{lem:tay} is useful.

For a completed field factor $L$ above $K_Z$, the image of $b$ belongs to $\cO_L$. By uniqueness of the
lift on separable extensions, its Taylor coefficients are the images of $\partial_i(b)$. With the
valuation normalized on $K_Z$, Lemma~\ref{lem:tay} and \eqref{eq:comparison} bound each of these
valuations below by $-i(a_Z+1)$. The equation of $A+B$ has order $a_Z+1$ at $Z$. This proves the general
bound.

At a smooth transverse point write $A=b_0(t=0)$ locally. For every positive integer $e$ prime to $p$ use
the base change $t=s^e$. The new chart is étale in the coordinates $(s,u)$, and the curve bound is
$eb_0(s=0)$ by composition of test curves. The Taylor substitution fixes $s$ and sends $u$ to $u+T$, so
it is compatible with the original substitution. Apply the preceding bound on the new chart, taking its
normalization in the pulled-back cover. Each original valuation above $t=0$ extends to some field factor
after this base change. On the original field $v_s=e v_t$ in the normalizations $v_s(s)=v_t(t)=1$.
Consequently
\[
                  v_t(\partial_i(b))\ge -ib_0-i/e .
\]
Let $e$ tend to infinity through integers prime to $p$. This proves \eqref{eq:clear} for a local
equation of $A$, including $b_0=0$.
\end{proof}

\subsection{Specialization in the normal direction}

Put $r=\ord_x(a|_C)$ and write $a(t,0)=t^r\epsilon(t)$ in $k[[t]]$, with $\epsilon(t)$ a unit. Blow up
$x$ and then the point of the strict transform of $C$ over $x$, for a total of $r$ successive point
blowups. The completed local chart at the resulting point has ring $A'=k[[t,v]]$,
with
\[
                         u=t^r v,\qquad C'=(v=0).
\]
For $r=0$ this denotes the original chart with $v=u$. Let $\mathcal S_0=\mathcal S\otimes_{\mathcal
R}k[[t]]$, where the map to $k[[t]]$ sets $u=0$.

\begin{prop}[Completed product]\label{prop:product}
At the indicated point of the blown-up surface there is an isomorphism of finite $A'$-algebras
\begin{equation}\label{eq:product}
            \mathcal S\otimes_{\mathcal R} A'
                        \ \simeq\ \mathcal S_0[[v]].
\end{equation}
After normalization both the covering surface and the scheme-theoretic inverse image of $C'$ are regular
above this point.
\end{prop}

\begin{proof}
Denote restriction to $\mathcal S_0$ by a bar. Define a homomorphism on $\mathcal S$ by
\begin{equation}\label{eq:series}
       b\longmapsto \sum_{i\ge0}
          \epsilon(t)^{-i}\,\overline{a^i\partial_i(b)}\,v^i.
\end{equation}
Lemma~\ref{lem:clear} makes every coefficient meaningful before specialization. The Taylor product rule
proves multiplicativity. In \eqref{eq:series}, on the base ring the coefficient of $v^i$ becomes
$t^{ri}\overline{\partial_i(b)}$. Hence on $\mathcal R$ this is precisely substitution of $u=t^rv$, by
formal étaleness of the coordinate chart. We obtain an $A'$-algebra map as in \eqref{eq:product}. Its
reduction modulo $v$ is the identity.

The finite $\mathcal R$-module $\mathcal S$ is free. Indeed its localizations at the maximal ideals
above $x$ are normal of dimension two, hence Cohen--Macaulay. A system of parameters of the regular
local ring $\mathcal R$ remains a system of parameters in those localizations, so the module has depth
two. The Auslander--Buchsbaum formula gives freeness. Thus both sides of \eqref{eq:product} are free of
the same finite rank over $A'$, and the assertion follows by Nakayama's
lemma.

The algebra $\mathcal S_0$ is finite free over $k[[t]]$ and generically étale because the generic point
of $C$ lies outside $B$. It is reduced. Its normalization is a finite product of complete discrete
valuation rings $\prod_j B_j$. The normalization of $\mathcal S_0[[v]]$
is
\[
                             \prod_j B_j[[v]] .
\]
This is a finite normal algebra and becomes equal to $\mathcal S_0[[v]]$ after inverting $t$, since the
quotient of the normalization of $\mathcal S_0$ by $\mathcal S_0$ is killed by a power of
$t$.

To compare with the geometric normalization, take the local ring of the blowup chart and pull back the
initial finite algebra to it. The pullback is finite free and generically étale, hence reduced. Its
normalization is finite by excellence. After completion that normalization is a product of normal
complete local rings because the local rings are excellent and normal. It remains birational to the
completed pullback. Indeed a nonzerodivisor clearing the denominators of a finite set of normalization
generators remains a nonzerodivisor by flatness of completion. The completed normalization is therefore
the one just calculated. On the $j$-th factor the equation of the inverse image of $C'$ is $v=0$ and the
quotient is $B_j$. Regularity of the complete local rings gives both
conclusions.
\end{proof}

\section{Connectedness on a surface}\label{sec:surface}

Let $P$ now be smooth and projective, and let $C$ be smooth, projective and integral. Retain the reduced
boundary $B$ and the marking $A$. Define
\[
 \begin{split}
  S_C&=\{x\in C\cap B\mid B\text{ is singular at }x
                       \text{ or the intersection is not transverse}\},\\
  \gamma(C)&=A\cdot C+\sum_{x\in S_C}i_x(C,B).
 \end{split}
\]
Here $i_x(C,B)$ is the local intersection multiplicity. By Lemma~\ref{lem:clear}, $\gamma(C)$ is exactly
the total number of blowups used by the construction in Section~\ref{sec:local}.

\begin{prop}\label{prop:surface}
If $C^2>\gamma(C)$, every connected finite étale cover of $P\setminus B$ bounded by $A$ remains
connected on $C\setminus B$.
\end{prop}

\begin{proof}
Perform the blowups of Proposition~\ref{prop:product} at each point of $C\cap B$, obtaining $P'$ with
strict transform $C'$. Each center is a point of multiplicity one on the current curve,
so
\begin{equation}\label{eq:square}
                         (C')^2=C^2-\gamma(C)>0.
\end{equation}
The cover is integral by normality and connectedness. Let $f\colon Y\to P'$ be the finite normalization
in its function field. Over the open curve the map is étale. At the remaining points of $C'$,
Proposition~\ref{prop:product} shows that $Y$ and $f^*C'$ are regular. In particular the components
$C_j$ of $f^*C'$ are disjoint and have multiplicity one.

Resolve the normal projective surface $Y$ away from $f^*C'$ by \cite[Tag 0BGP]{Stacks}. Use the same
notation for the composite map and the curves on this smooth surface. Each $C_j$ maps finitely onto
$C'$. The projection formula gives
\[
             C_j^2=C_j\cdot f^*C'=\deg(C_j/C')\,(C')^2>0 .
\]
By \eqref{eq:square}, two disjoint curves with positive square contradict the Hodge index theorem. Hence
$f^*C'$ is integral, and removing the points over $C\cap B$ leaves a connected
curve.
\end{proof}

The argument only uses the function field of the connected cover, étaleness along the open part of $C$,
and the local hypotheses near its boundary points. One may therefore resolve a normal base surface away
from $C$ first. A second useful consequence is that $C^2>(A+B)\cdot C$ always suffices, whereas
$C^2>A\cdot C$ suffices when $S_C$ is empty.

\subsection{A numerical estimate for disconnected restrictions}

Proposition~\ref{prop:jac} uses only the first differential of the covering map. It gives a separate
connectedness criterion and measures the number of components without any transversality
requirement.

\begin{prop}\label{prop:jac}
Let the cover be Galois of degree $n$ and suppose $C^2>0$. Let $f\colon S\to P$ be the composite of the
normalization in the cover with its minimal resolution. Put $J=\operatorname{div}(\det df)$. If the
restriction over $C\setminus B$ has $q$ connected components, then
\begin{equation}\label{eq:jac}
          n(1-1/q)\, C^2 \ \le\ J\cdot f^*C
                         \ \le\ 2n(A+B)\cdot C.
\end{equation}
\end{prop}

\begin{proof}
For \eqref{eq:jac}, the minimal resolution may be obtained by contracting exceptional smooth rational
curves of self-intersection $-1$ over the normalization \cite[Tag 0C2N]{Stacks}. We have $J\sim
K_S-f^*K_P$. At a prime $Z'$ dominating a component $Z$ of $B$, let $L/K_Z$ be the corresponding
extension of completed fields and $e$ its ramification index. The multiplicity of $J$
is
\[
               \operatorname{length}_{\cO_L}
                          \Omega^1_{\cO_L/\cO_{K_Z}}.
\]
Indeed, near the generic point the map is finite and its differential is generically an isomorphism of
rank-two bundles. The length of its cokernel is the determinant order. Completing the base discrete
valuation ring separates the factors above $Z$ and formation of the relative differentials commutes with
this base change.

There are at most two nonzero elementary divisors. For a non-étale extension, each exponent is strictly
less than $e\,c(L/K_Z)$ by \cite[Proposition 7.3]{AS}, where $c$ is the nonlogarithmic conductor. By
\eqref{eq:comparison} this is at most $e(a_Z+1)$. In the étale case the module is zero. Summing with the
full residue degrees, including the inseparable parts, gives
\[
                  f_*J\le 2n(A+B)
\]
because $\sum_{Z'|Z}e_{Z'}[k(Z'):k(Z)]=n$ by freeness over the base discrete valuation ring. Contracted
curves make no contribution to this pushforward. Intersect with $C$, distinct from each component of
$B$, to obtain the upper bound.

Write $F=f^*C=\sum_{i=1}^q C_i+E$ for the closures of the components on the open curve and the effective
contracted part. The Galois group permutes those components transitively, so their degrees over $C$ are
$b=n/q$. Projection gives $F^2=nC^2$ and $F\cdot C_i=bC^2$. Hodge index therefore
implies
\[
        C_i^2\le \frac{b^2}{n}C^2,\qquad
        \sum_i C_i\cdot (F-C_i)\ge n(1-1/q)C^2 .
\]
For the normalization $\widetilde C_i$ the map to $C$ is separable. Adjunction and Riemann--Hurwitz give
\[
 C_i^2+K_S\cdot C_i=2p_a(C_i)-2
    \ge 2g(\widetilde C_i)-2
    \ge b(C^2+K_P\cdot C).
\]
Hence $C_i\cdot(F-C_i)\le J\cdot C_i$. For every contracted prime $T$, Hodge index applied to the
pullback of an ample class gives $T^2<0$. If $p_a(T)=0$, then $T$ is a smooth rational curve and
minimality gives $T^2\le-2$. In either case adjunction yields $J\cdot T=K_S\cdot T=2p_a(T)-2-T^2\ge0$.
Thus $J\cdot E\ge0$. Summation proves the lower bound in \eqref{eq:jac}.
\end{proof}

\section{A fixed section in every dimension}\label{sec:cut}

\subsection{Reduction to a surface}

Fix a degree $d$ section $M$ satisfying the geometric conditions of Section~\ref{sec:intro}. We impose
either transversality and \eqref{eq:degree}, or just \eqref{eq:rough}. General degree $d$ sections
satisfy the geometric conditions and transversality. Indeed, apply Bertini in the Veronese embedding to
$X$, to $X_{\reg}$ and to the smooth open of $\Delta$ outside $X_{\sing}$. The excluded locus $\Sigma$
has codimension at least two in $X$, so a general section meets it in dimension at most
$m-3$.

Now choose a connected finite étale cover $V\to U$ bounded by $R$. It stays connected over $U_0=U\cap
X_{\reg}$ since $V$ is normal and integral. We cut by $m-2$ general hyperplanes in the original
embedding, taking no cuts when $m=2$. The resulting surface $T$, taken with its reduced structure, has
the following properties.
\begin{enumerate}
\item $T$ is integral, smooth over $X_{\reg}$, and meets $X_{\sing}$ in at most finitely many points.
\item $C=T\cap M$ is a smooth integral curve in $X_{\reg}$ meeting $U$. In the transverse case it avoids
$\Sigma$ and meets the reduced boundary of $T$ transversely at smooth
points.
\item The preimage of $T\cap U_0$ in $V$ is integral.
\end{enumerate}
The first two conditions follow by successive Bertini and dimension estimates on $X$, $M$ and the
indicated smooth strata. For the third, on the cover of the smooth open use the base-point-free linear
system pulled back from projective space. Before each cut its image has dimension at least three. For
the irreducibility criterion of \cite[Tag 0G4F]{Stacks}, take two hyperplanes with independent
differentials at a common smooth point of the image and a third missing that point. The first two
pullbacks have a component of codimension two through a point over it by étaleness. The third pullback
misses that point, and the whole system has empty base locus. Smoothness follows by étaleness over the
smooth section. Only the auxiliary hyperplanes depend on $V$.

Let $g\colon P\to T\subset X$ resolve the normalization of $T$, isomorphically over $T\cap X_{\reg}$. No
modification meets $C$, so we also denote its lift by $C$ and have $C=g^*M$. Pull back $V$ over the
complement of $B=(g^*D)_{\red}$. This cover is connected since it is connected on the dense open over
$T\cap U_0$, and its bound is $A=g^*R$ by composition of curve tests. The projection formula
gives
\begin{equation}\label{eq:surfaceint}
          C^2=d^2 H^m,\qquad
          A\cdot C=d R\cdot H^{m-1},\qquad
          B\cdot C\le d\Delta\cdot H^{m-1}.
\end{equation}
For the last inequality, intersect the cycle $\Delta$ successively with the auxiliary hyperplanes. In
the smooth open every prime of the reduced boundary cut occurs with multiplicity at least one.
Components arising from resolution miss $C$. Intersecting with $M$ gives the claimed bound, including
when $\Delta$ is only a Weil divisor on $X$.

By \eqref{eq:surfaceint}, in the transverse case $\gamma(C)=A\cdot C$, so \eqref{eq:degree} yields
$C^2>\gamma(C)$. In the general case use $\gamma(C)\le (A+B)\cdot C$ and \eqref{eq:rough}.
Proposition~\ref{prop:surface} proves connectedness on $C\cap U$. A disconnection over $M\cap U$ would
persist there, since every component of a finite étale cover of a connected base surjects. The same
argument gives connectedness over $M\cap U_0$.

\subsection{The common quotient}

Let $\Pi=\pi_1^{\et}(U)$ and put
\[
          \pi_1^{\et}(U,R)=\Pi\big/\bigcap_\rho\ker\rho ,
\]
where $\rho$ runs through the finite continuous quotients bounded by $R$. A finite étale cover bounded
on its sheets has a Galois closure with the same bound, because the permutation image acts faithfully.
The image of any finite product of bounded quotient maps is again a bounded quotient. Connectedness of
the pullback of a Galois cover is equivalent to surjectivity onto the corresponding finite group. Thus
the image of $\pi_1^{\et}(M\cap U)$ in $\pi_1^{\et}(U,R)$ is dense by the finite product assertion, and
closed by compactness.

For a lisse $\Ql$-sheaf with the given bound, its monodromy image is a compact Hausdorff quotient of
$\Pi$, hence profinite. Every finite continuous quotient of the image satisfies the curve bound. It
follows that the whole representation factors through $\pi_1^{\et}(U,R)$, which proves equality of the
actual images and therefore of their Zariski closures. This finishes the proof of
Theorem~\ref{th:main}.

\subsection{Successive sections}

\begin{proof}[Proof of Theorem~\ref{th:curve}]
Starting with $X_0=X$, take $X_{i+1}$ to be the reduction of a general degree $d$ cut on $X_i$. Choose
the successive cuts so that $X_i$ is integral, smooth in $X_{\reg}$, transverse to the smooth boundary
there outside $\Sigma$, and
\[
                      \dim(X_i\cap\Sigma)\le m-i-2.
\]
These are finitely many Bertini conditions. In particular the final curve is smooth and misses $\Sigma$.

We explain why no normality assertion on intermediate sections is needed. Fix a cover as above and
induct on its connectedness over $X_i\cap U_0$. The assertion holds at $i=0$. On the smooth part
$X_i\cap X_{\reg}$ use the auxiliary cuts just constructed, with $X_{i+1}$ as the fixed section. The
induction hypothesis supplies an integral cover on $X_i\cap U_0$. The auxiliary surface meets the
excluded locus in at most finitely many points, and the testing curve avoids it. On the resolution of
this surface pull the cover back from the original $U$ everywhere it is defined. It is connected by the
auxiliary Bertini choice. All curve bounds still follow by composition into
$X$.

Writing $H_i=H|_{X_i}$ and $t=m-i$, we have
\[
 H_i^t=d^iH^m,\qquad
 (R|_{X_i})\cdot H_i^{t-1}=d^i R\cdot H^{m-1}.
\]
These identities hold because each cut has multiplicity one at its generic point. Hence
\eqref{eq:degree} applies at every step, and the resulting transverse curve on the auxiliary surface has
positive square after the blowups. As above, connectedness on this curve gives connectedness on
$X_{i+1}\cap U_0$. This proves the induction, and the common quotient argument gives the
theorem.
\end{proof}

\begin{cor}\label{cor:open}
Let $U$ be smooth, connected and quasi-projective over $k$, of dimension at least two. Fix a normal
proper compactification $\bar U$ and an effective Cartier divisor supported on $\bar U\setminus U$.
There is a single smooth connected closed curve in $U$ preserving the monodromy images of all lisse
sheaves whose Swan conductors on curves are bounded by this divisor.
\end{cor}

\begin{proof}
By the refined Chow lemma \cite[Corollary 2.6]{Con}, take a projective modification of $\bar U$ that is
an isomorphism over $U$. Blow up the boundary ideal and normalize to make the complement of $U$ the
support of an effective Cartier divisor on a normal projective compactification. The marking pulls back
and the Swan bound implies the break bound by composition. Apply Theorem~\ref{th:curve} and intersect
the resulting projective curve with $U$.
\end{proof}

\section{Curves over finite fields}\label{sec:finite}

\begin{theorem}\label{th:finite}
Let $X,D,R,U$ be defined over a finite field $k_0$, with $X$ geometrically integral and normal
projective of dimension at least two and $U$ smooth. Impose the curve bound after extension to
$\overline{k_0}$. There is a smooth geometrically connected curve in $U$ defined over $k_0$ that
preserves both geometric and arithmetic monodromy images of every such lisse sheaf. The curve may be
required to pass through any given finite set of closed points of $U$ with prescribed tangent lines
defined over their residue fields.
\end{theorem}

\begin{proof}
We choose successive hypersurfaces over $k_0$, allowing the degrees $d_i$ to increase. At stage $i$ require
\[
                    d_i H^m>(R+D)\cdot H^{m-1}.
\]
In the degree identities of the preceding section the common multiplier is now the product of the
preceding degrees. We use the criterion without transversality and the effective Cartier divisor $D$ in
place of its reduction to dominate every reduced boundary cut.

For each stage prescribe the values and first derivatives at the marked points. The values are zero and
the differentials on the current smooth tangent spaces are nonzero forms vanishing on the prescribed
lines. Such choices are possible while the current dimension is at least two. The lines remain in the
tangent spaces at the next stage and equal them at the last step. Also require the hypersurface to miss
a closed point on each geometric component of the current intersections with $X_{\sing}$ and with $|D|$.
Choose one geometric point per component and take its full finite Frobenius orbit. These requirements
are disjoint from the prescribed points because $U$ is smooth. They ensure the excluded strata drop
dimension and the integral cut meets $U$.

All these restrictions can be imposed on a finite subscheme of the ambient projective space. Smoothness
on the current smooth open away from that subscheme, together with the restrictions, has positive
density by Poonen \cite[Theorem 1.2]{Poo}. Geometric irreducibility has density one by Charles and
Poonen \cite[Theorem 1.1]{CP}. Thus both conditions hold for some hypersurface in every sufficiently
large degree. Take the reduction and continue. Over the algebraic closure the same induction as in
Theorem~\ref{th:curve}, using \eqref{eq:rough}, proves the geometric
assertion.

Finally, both the curve and $U$ are geometrically connected. Their arithmetic fundamental groups map
onto $\Gal(\overline{k_0}/k_0)$. Given an element of the arithmetic fundamental group of $U$, first
match its image in this Galois group by an element from the curve. The difference is geometric, and its
monodromy can be matched by a geometric element from the curve. This proves the arithmetic
assertion.
\end{proof}

\begin{cor}
The curve of Theorem~\ref{th:finite} preserves the geometric and arithmetic Tannakian monodromy groups
of every geometrically semisimple overconvergent $F$-isocrystal on $U$ admitting a compatible
geometrically semisimple lisse étale companion with the prescribed bound.
\end{cor}

\begin{proof}
Choose a common geometric base point on the curve. For the étale companion the geometric monodromy
groups agree by Theorem~\ref{th:finite}. Apply D'Addezio \cite[Theorem 4.4.2(i)]{DA} to the morphism of
smooth geometrically connected pointed varieties and these compatible coefficient objects. This gives
the geometric assertion for the isocrystal. The arithmetic assertion follows from \cite[Lemma
4.4.1(i)]{DA}.
\end{proof}

\section{Sharpness and the role of the boundary}\label{sec:sharp}

Let $X=\PP_k^2$, let $D$ be the line at infinity and take $R=dD$ with $d\ge1$. Given a smooth integral
degree $d$ plane curve transverse to infinity, write $F(x,y)$ for its affine equation. The
Artin--Schreier cover
\begin{equation}\label{eq:artin}
                    z^p-z=F(x,y)
\end{equation}
of $\AAff_k^2$ is finite étale and bounded by $R$. Indeed on each test curve the pole order at a
puncture is at most $d$ times the local intersection with infinity. In the complete local field,
subtracting terms $h^p-h$ successively removes leading poles of order divisible by $p$, as the residue
field is perfect. A remaining pole of order $b$ prime to $p$ gives upper break $b$. To see this,
normalize the extended valuation so that the base parameter $\pi$ has value $p$ and the Artin--Schreier
root has value $-b$. Choose integers $j,l$ with $1\le j<p$ and $pl-bj=1$. For every nontrivial
translation of the root by an element of $\FF_p$, the difference between the uniformizer $\pi^l z^j$ and
its translate has valuation $1+b$. This gives the single lower and upper break. A regular right hand
side gives an unramified extension.

The cover is connected. Otherwise $F=g^p-g$ in the rational function field, and the pole order of $F$ at
infinity would be divisible by $p$. Even if $p\mid d$, the leading coefficient in the residue field
would have to be a $p$-th power. In the chart with parameter $1/x$ it is the top binary form evaluated
at $(1,y/x)$. Transversality makes its zeros simple, and for $p\mid d$ there is at least one finite zero
since $d\ge2$. This is impossible.

On the chosen curve the cover \eqref{eq:artin} splits completely. Thus at equality in \eqref{eq:degree}
every general section has a bounded cover that it fails to detect. Passing to a faithful character of
$\mathbb Z/p$ gives the same obstruction in rank one. The order of the quantifiers is essential here,
since the cover is chosen after the section.

Finally, even a tame cover can split along a non-transverse section. In $\PP^2$ with coordinates
$[X:Y:Z]$ remove the lines $X=0$ and $Z=0$. For $s>1$ prime to $p$ the connected Kummer cover $w^s=X/Z$
is tame. In the affine chart $Z=1$ it splits on $X=Y^s$. Taking $s=2$ when $p\ne2$ gives a smooth
projective conic tangent to both lines. This explains the need for a boundary condition if the degree
criterion is to involve $R$ alone.

\end{document}